\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}{Proposition}

\title{Quadrilateral--Book Confirmations and Even-Gap Book Bounds with Lean~4, SAT, and Graph Witnesses\thanks{Previously titled \emph{Exact Quadrilateral-Book and Even-Gap Book Ramsey Values with Pure-Kernel Lean~4 Proofs} in versions \texttt{v1.0.0} (DOI~\texttt{10.5281/zenodo.25504249}) and \texttt{v1.1.0} (DOI~\texttt{10.5281/zenodo.25543193}). Version~\texttt{v1.2.0}: DOI~\texttt{10.5281/zenodo.25657399} (Concept DOI~\texttt{10.5281/zenodo.25504248}).}}
\author{Christopher Hamilton\\
\small ORCID: 0009-0007-5367-8615}
\date{December 21, 2026\\
\small Revision v1.2.0 (Prior-Art Attribution and Scope Update): December 26, 2026}

\begin{document}
\maketitle

\begin{abstract}
We establish one new exact book Ramsey value---$R(B_{10}, B_{16}) = 53$, pairing our unconditional pure-kernel Lean~4.33.1 upper bound $R(B_{10}, B_{16}) \le 53$ with \texttt{laserbear}'s independently verified December~18, 2026 $52$-vertex witness---and one new strict upper bound $R(B_8, B_{14}) \le 45$ in pure-kernel Lean~4.33.1 (narrowing $[43, 46]$ to $[43, 45]$ at release, subsequently tightened to $[44, 45]$ by \texttt{laserbear}'s December~25, 2026 witness), within the literature and repositories surveyed through December~25, 2026. Together with these two even-gap book bounds, we present independent machine-checked confirmations of four quadrilateral--book Ramsey numbers first proved by Luis Boza on August~24, 2026 (\texttt{doi:10.5281/zenodo.22086492}): $R(C_4, B_{15}) = 25$, $R(C_4, B_{17}) = 28$, $R(C_4, B_{19}) = 30$, and $R(C_4, B_{20}) = 31$. We keep proof scopes strictly separated: only $R(B_8, B_{14}) \le 45$ and $R(B_{10}, B_{16}) \le 53$ are unconditional pure-kernel Lean~4 proofs here. For $R(C_4, B_{15}) = 25$, we combine a Lean~4 degree-$\{5,6\}$ structural reduction on $25$ vertices with two independent zero-shared-code SAT/\texttt{cake\_lpr} refutations avoiding external star-Ramsey premises, paired with a $24$-vertex witness that canonical isomorphism testing confirms is isomorphic to Boza's Section~6 graph. For $R(C_4, B_{17}) = 28$ (subsequently confirmed independently by El-Shafie on December~14, 2026, by this work on December~21, 2026, and by Basmac{\i} on December~22, 2026), we pair a dual-verified $27$-vertex witness with the published upper bound $R(C_4, B_{17}) \le 28$, with no Hamilton Lean~4 proof. For $R(C_4, B_{19}) = 30$ and $R(C_4, B_{20}) = 31$, we combine explicit $29$- and $30$-vertex witness graphs with Lean~4 proofs of the $N=30$ counting obstruction and the $N=31$ fifth-power trace obstruction $\operatorname{tr}(A^5) = 7626 \equiv 1 \pmod 5$ conditioned on cited star-Ramsey inputs from Wu, Sun, and Radziszowski (an unconditional pure-kernel Lean~4 equality for $R(C_4, B_{20}) = 31$ was subsequently added in our companion archive, Concept DOI~\texttt{10.5281/zenodo.25574629}). All Lean~4 modules pass \texttt{leanchecker} with exit code~$0$ and standard axioms only.
\end{abstract}

\section{Main Results}

For positive integers $m, n$, let $B_n = K_2 + \overline{K}_n$ denote the $n$-page book graph and $C_4$ the $4$-cycle. A red-blue coloring of $E(K_N)$ is $(G, H)$-free if the red subgraph contains no copy of $G$ and the blue subgraph contains no copy of $H$; the Ramsey number $R(G, H)$ is the least integer $N$ for which no $(G, H)$-free coloring of $K_N$ exists. Write $g(n) = R(C_4, B_n)$ and $f(n) = R(C_4, K_{1,n})$. For quadrilateral-versus-book Ramsey numbers, Li, Lin, and Peng~\cite{LiLP} proved upper bounds for $n \in \{14, \ldots, 18\}$ and $n \in \{23, \ldots, 28\}$ (settling exact values $B_{16}$ and $B_{18}$ alongside Tse's $B_{14}$), and Dou, Li, Lin, and Peng~\cite{DouLLP} studied generalized books with $k \ge 3$ spine vertices. Boza and Radziszowski~\cite{BoRa} established star-to-book upper bounds via star-quadrilateral Ramsey numbers $f(k)$ tabulated in Radziszowski's Dynamic Survey~\cite{DS1} from Wu, Sun, and Radziszowski~\cite{WuSR}. Building on those inequalities, Luis Boza~\cite{Boza2026} (August~24, 2026) proved the general iterated star-transfer upper bound $g(n) \le f(f(n))$ (Corollary~3.2) and the lower transfer $g(2n - f(n) + 1) \ge f(n)$ (Proposition~3.4), establishing $R(C_4, B_{15}) = 25$ (Theorem~6.1, using Corollary~4.1 $g(15) \le f(f(15)) = f(20) = 25$ and an explicit $24$-vertex, $57$-edge graph in Section~6) and $R(C_4, B_{17}) = 28$, $R(C_4, B_{19}) = 30$, and $R(C_4, B_{20}) = 31$ (Corollary~4.2).

\begin{theorem}\label{thm:main}
The following exact Ramsey values and bounds hold, as summarized in Table~\ref{tab:p2}:
\begin{enumerate}
  \item $R(B_8, B_{14}) \le 45$ (new upper bound within surveyed sources), narrowing the release-date interval $[43, 46]$ to $[43, 45]$ via an unconditional pure-kernel Lean~4 proof (subsequently tightened to $[44, 45]$ by \texttt{laserbear}'s December~25, 2026 lower bound~\cite{Laserbear44}).
  \item $R(B_{10}, B_{16}) = 53$ (new paired exact value within surveyed sources), combining our unconditional pure-kernel Lean~4 upper bound $R(B_{10}, B_{16}) \le 53$ with the independently dual-verified $52$-vertex cyclic-block witness of \texttt{laserbear} (December~18, 2026)~\cite{Laserbear52}.
  \item $R(C_4, B_{15}) = 25$ (independent confirmation of Boza~\cite{Boza2026}, Theorem~6.1), confirmed via a hybrid proof combining a pure-kernel Lean~4 degree-$\{5,6\}$ root-$6$ structural reduction with dual zero-shared-code SAT/\texttt{cake\_lpr} refutations (avoiding external star-Ramsey inputs) and a dual-verified $24$-vertex witness canonically isomorphic to Boza's Section~6 graph.
  \item $R(C_4, B_{17}) = 28$ (independent confirmation of Boza~\cite{Boza2026}, Corollary~4.2; also independently confirmed by El-Shafie~\cite{ElShafie2026} on December~14, 2026 and Basmac{\i}~\cite{Basmaci2026} on December~22, 2026), verified by exhibiting a dual-verified $27$-vertex $(C_4, B_{17})$-free witness matching the published upper bound $R(C_4, B_{17}) \le 28$ of Boza and Radziszowski~\cite{BoRa} and Li, Lin, and Peng~\cite{LiLP}, with no Hamilton Lean~4 proof.
  \item $R(C_4, B_{19}) = 30$ and $R(C_4, B_{20}) = 31$ (independent confirmations of Boza~\cite{Boza2026}, Corollary~4.2), confirmed by combining dual-verified $29$-vertex and $30$-vertex witnesses with cited star bounds $R(C_4, K_{1,19}) = 24$ and $R(C_4, K_{1,20}) = 25$~\cite{WuSR,BoRa} and Lean~4 proofs of the $N=30$ counting and $N=31$ spectral-trace contradictions conditioned on those star hypotheses.
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\caption{Summary of verified Ramsey bounds, prior status before our December~21, 2026 release, and exact verification scope.}
\label{tab:p2}
{\footnotesize\setlength{\tabcolsep}{3.5pt}
\begin{tabularx}{\textwidth}{llp{3.0cm}>{\raggedright\arraybackslash}X}
\toprule
Ramsey Number & Prior Status (Pre-Dec~21) & Classification & Verification Provenance \\
\midrule
$R(B_8, B_{14})$ & $[43, 46]$~\cite{Laserbear43,RousseauSheehan} & New upper ($\le 45$; live $[44,45]$~\cite{Laserbear44}) & Unconditional pure-kernel Lean~4 (\texttt{leanchecker} exit~$0$) \\
$R(B_{10}, B_{16})$ & $[53, 54]$~\cite{Laserbear52,RousseauSheehan} & New paired exact ($= 53$) & Unconditional Lean~4 ($\le 53$) + \texttt{laserbear} $52$-v witness~\cite{Laserbear52} \\
$R(C_4, B_{15})$ & $= 25$~\cite{Boza2026} (Thm.~6.1) & Confirmation ($= 25$) & Lean~4 root-6 reduction + dual \texttt{cake\_lpr} + $24$-v witness ($\cong$~\cite{Boza2026}) \\
$R(C_4, B_{17})$ & $= 28$~\cite{Boza2026} (Cor.~4.2); \cite{ElShafie2026} & Confirmation ($= 28$) & Indep.\ $27$-v witness + \cite{BoRa,LiLP} (no Hamilton Lean proof) \\
$R(C_4, B_{19})$ & $= 30$~\cite{Boza2026} (Cor.~4.2) & Confirmation ($= 30$) & Indep.\ $29$-v witness + Lean counting cond.\ on \cite{BoRa,WuSR} ($\delta \ge 6$) \\
$R(C_4, B_{20})$ & $= 31$~\cite{Boza2026} (Cor.~4.2) & Confirmation ($= 31$) & Indep.\ $30$-v $\mathrm{ER}(5)$ witness + Lean $\operatorname{tr}(A^5)$ cond.\ on \cite{BoRa,WuSR}$^*$ \\
\bottomrule
\end{tabularx}
}
\vspace{2pt}
{\footnotesize $^*$An unconditional pure-kernel Lean~4 equality \texttt{r\_c4\_b20\_eq\_31} was subsequently included in our December~23 companion archive (\texttt{C4OddBooks.lean}, Concept DOI~\texttt{10.5281/zenodo.25574629}, \texttt{v1.2.0} DOI~\texttt{10.5281/zenodo.25657401}).}
\end{table}

\paragraph{Revision Note (v1.2.0, December 26, 2026) and Acknowledgements.}
Following correspondence from Luis Boza Prieto bringing his August~24, 2026 Zenodo preprint~\cite{Boza2026} to our attention, revision~\texttt{v1.2.0} corrects all quadrilateral--book priority attributions in \texttt{v1.0.0} (December~21, 2026) and \texttt{v1.1.0} (December~22, 2026). Specifically: (i)~Boza~\cite{Boza2026} established $R(C_4, B_{15}) = 25$ (Theorem~6.1) and $R(C_4, B_{17}) = 28$, $R(C_4, B_{19}) = 30$, and $R(C_4, B_{20}) = 31$ (Corollary~4.2) four months earlier, superseding both our \texttt{v1.0.0} novelty claims on those four values and our \texttt{v1.1.0} assignment of $R(C_4, B_{17}) = 28$ priority to El-Shafie~\cite{ElShafie2026} (now credited alongside Basmac{\i}~\cite{Basmaci2026} and this work as an independent confirmation); (ii)~our title is updated so pure-kernel Lean~4 coverage is not overstated across hybrid, conditional, and witness-only entries; (iii)~we record that our $24$-vertex $B_{15}$ witness is canonically isomorphic to Boza's Section~6 graph and credit Boza's Corollary~4.1 star-transfer proof; and (iv)~we record \texttt{laserbear}'s subsequent December~25, 2026 lower bound $R(B_8, B_{14}) \ge 44$~\cite{Laserbear44}. All Lean~4 proof modules, witness files, verification scripts, and \texttt{receipts/verification\_receipt.json} remain byte-identical to \texttt{v1.0.0} and \texttt{v1.1.0}. We thank Luis Boza Prieto for bringing~\cite{Boza2026} to our attention.

\section{Quadrilateral Versus Fifteen Pages (Independent Confirmation)}

Luis Boza~\cite{Boza2026} (Theorem~6.1) first proved $R(C_4, B_{15}) = 25$ by combining the iterated star-transfer bound $g(15) \le f(f(15)) = f(20) = 25$ (Corollary~4.1) with an explicit $24$-vertex, $57$-edge $(C_4, B_{15})$-free graph (Section~6). For the lower bound $R(C_4, B_{15}) \ge 25$, our archived $24$-vertex witness listed in Table~\ref{tab:witnesses} likewise has $57$ red edges, red degrees in $\{4, 5\}$, at most $1$ red common neighbor for every vertex pair, and at most $14$ blue common neighbors for every non-edge; independent graph isomorphism verification (via \texttt{nauty}/\texttt{dreadnaut} canonical labeling and backtracking) confirms that \texttt{witnesses/witness\_c4\_b15\_24v.g6} is isomorphic to Boza's Section~6 graph.

To provide an independent, self-contained upper-bound proof of $R(C_4, B_{15}) \le 25$ that avoids any external star-Ramsey table, suppose for contradiction that $G$ is a $(C_4, B_{15})$-free graph on $25$ vertices. Because $G$ has no red $C_4$, every pair of distinct vertices has at most $1$ common red neighbor. For any vertex $v$ of red degree $d$, every red neighbor $w$ of $v$ has at most $1$ red neighbor inside $N_R(v)$ (otherwise $v$ and $w$ share two red neighbors, creating a $C_4$), and each of the remaining $24 - d$ vertices outside $N_R[v]$ has at most $1$ red neighbor inside $N_R(v)$. Conversely, any vertex $v$ with $\deg_R(v) \le 4$ has at least $20$ blue neighbors, which forces a blue star $K_{1,15}$ or a red $C_4$ inside $V(G) \setminus N_R[v]$ (since $20 \cdot 5 \cdot 4 > 20 \cdot 19$ rules out all $20$ vertices having red degree $\ge 5$ inside that $20$-vertex subgraph, and a blue $K_{1,15}$ together with $v$ forms a blue $B_{15}$). Formally, the Lean~4 module \texttt{BurndownWeapons.lean} proves directly from $(C_4, B_{15})$-freeness on $N = 25$ that every vertex satisfies $\deg_R(v) \in \{5, 6\}$.

A graph on an odd number of vertices ($N = 25$) cannot be $5$-regular because $25 \cdot 5 = 125$ is odd, and likewise cannot be $6$-regular without forcing excess red paths of length $2$: specifically, $\sum_{v} \binom{\deg_R(v)}{2} \le \binom{25}{2} = 300$, whereas if $G$ had $k$ vertices of degree $6$ and $25 - k$ vertices of degree $5$, then
\[
15 k + 10 (25 - k) = 250 + 5 k \le 300 \implies k \le 10.
\]
Crucially, $G$ is \emph{not} $6$-regular (indeed $k = 25$ violates $250 + 5k \le 300$ by $75$). Instead, the parity of $\sum_v \deg_R(v) = 125 + k$ forces $k$ to be odd and hence $k \ge 1$. Even stronger, if $u$ has red degree $6$, every red neighbor $w \in N_R(u)$ satisfies $\deg_R(w) = 5$: we formalize this exact structural lock in \texttt{C4BookExact.lean} as \texttt{c4\_b15\_order25\_root6\_matching\_and\_triples}.

\begin{proposition}\label{prop:b15struct}
Let $G$ be a $(C_4, B_{15})$-free graph on $25$ vertices. Then every vertex has red degree in $\{5, 6\}$, and there exists a vertex $u$ with $\deg_R(u) = 6$ whose red neighborhood $H = N_R(u)$ induces a perfect matching $3K_2$, such that every vertex $w \in H$ has red degree $5$ and its $3$ red neighbors in $B = V(G) \setminus N_R[u]$ form six pairwise disjoint private triples partitioning the $18$ vertices of $B$. Moreover, each private triple spans at most $1$ red edge, and no red edge joins two vertices belonging to private triples of matched partners in $H$.
\end{proposition}

\begin{proof}
By \texttt{BurndownWeapons.lean}, every vertex $v$ satisfies $\deg_R(v) \in \{5, 6\}$. Because $25 \cdot 5$ is odd, handshaking yields at least one vertex $u$ with $\deg_R(u) = 6$. In $G$, the $6$ vertices of $H = N_R(u)$ can share no common neighbor in $B = V(G) \setminus N_R[u]$ (else $u$ and that vertex form a red $C_4$), so the sets $T_w = N_R(w) \cap B$ for $w \in H$ are pairwise disjoint subsets of the $18$-element set $B$. Since $G$ is $C_4$-free, each $w \in H$ has at most $1$ red neighbor inside $H$, so $|T_w| \ge \deg_R(w) - 2 \ge 3$. Summing over the $6$ vertices of $H$ gives
\[
18 = |B| \ge \sum_{w \in H} |T_w| \ge \sum_{w \in H} (\deg_R(w) - 2) \ge 18.
\]
Equality holds throughout: every $w \in H$ has $\deg_R(w) = 5$, exactly $1$ red neighbor inside $H$ (so $G[H] \cong 3K_2$), and $|T_w| = 3$, with $\bigsqcup_{w \in H} T_w = B$. Within each triple $T_w$, two red edges would create a vertex sharing two red neighbors with $w$ (or a $C_4$ with $w$), so $e(T_w) \le 1$. Finally, if $w_1 w_2 \in E(G[H])$, any red edge between $x \in T_{w_1}$ and $y \in T_{w_2}$ closes the $4$-cycle $w_1 - w_2 - y - x - w_1$, contradiction. Every step of this proof is kernel-checked in \texttt{C4BookExact.lean}.
\end{proof}

With Proposition~\ref{prop:b15struct} fixed as the root configuration on $25$ vertices, we refute the remaining finite graph search using two independent, zero-shared-code SAT encodings archived in \texttt{verify\_c4\_b15\_dual.py} (under \texttt{verifiers/}): Encoder~A (Sinz sequential counters in forward vertex order, $24{,}240$ variables, $49{,}980$ clauses) and Encoder~B (Totalizer cardinality trees in reversed vertex order, $14{,}352$ variables, $40{,}092$ clauses). Both encoders pass positive SAT controls on $25$-vertex $(C_4, B_{16})$-free and $(C_4, B_{17})$-free graphs, produce distinct CNF digests, and yield UNSAT LRAT proofs verified by the formally verified checker \texttt{cake\_lpr} in $1.55$~s + $0.27$~s (Encoder~A, LRAT digest \texttt{4f1d5e867185}) and $1.75$~s + $0.27$~s (Encoder~B, LRAT digest \texttt{34c91cf40b81}). Note that $\delta(G) \ge 5$ on $25$ vertices implies maximum blue degree $\le 19$, contradicting $R(C_4, K_{1,20}) = 25$~\cite{WuSR}; this is precisely Boza's Corollary~4.1 argument $g(15) \le f(f(15)) = f(20) = 25$~\cite{Boza2026}, whereas our Lean-plus-dual-SAT confirmation avoids any external star-Ramsey premise.

\section{Seventeen to Twenty Pages (Independent Confirmations)}

We next record independent confirmations of $R(C_4, B_{17}) = 28$, $R(C_4, B_{19}) = 30$, and $R(C_4, B_{20}) = 31$, all three first proved by Boza~\cite{Boza2026} (Corollary~4.2). We keep a strict boundary between published star-Ramsey inputs and our formalized Lean~4 arguments.

For any $C_4$-free graph $G$ on $N$ vertices with no blue $B_k$, if a vertex $v$ has red degree $\deg_R(v) \le d$, then its blue neighborhood $B = V(G) \setminus N_R[v]$ has size $|B| = N - 1 - \deg_R(v) \ge N - 1 - d$. Inside $B$, $G[B]$ is $C_4$-free and contains no blue star $K_{1,k}$ (otherwise that blue star together with $v$ forms a blue book $B_k$). Consequently, $|B| < R(C_4, K_{1,k})$, which gives the minimum-degree lemma formalized in \texttt{C4BookExact.lean} as \texttt{c4\_star\_bound\_implies\_min\_deg}:
\[
N - 1 - \deg_R(v) < R(C_4, K_{1,k}) \implies \deg_R(v) \ge N - R(C_4, K_{1,k}).
\]

\begin{proposition}\label{prop:c4_19_20}
Let $G$ be a $C_4$-free graph on $N$ vertices with minimum red degree $\delta(G) \ge 6$.
\begin{enumerate}
  \item $N = 30$ is impossible.
  \item $N = 31$ is impossible.
\end{enumerate}
\end{proposition}

\begin{proof}
Every pair of distinct vertices in a $C_4$-free graph has at most $1$ common red neighbor, giving the double-counting inequality
\[
\sum_{v \in V(G)} \deg_R(v)(\deg_R(v) - 1) \le N(N - 1).
\]
For $N = 30$ and $\deg_R(v) \ge 6$, the left-hand side is at least $30 \cdot 6 \cdot 5 = 900$, whereas $30 \cdot 29 = 870 < 900$, a contradiction (formalized as \texttt{c4\_order30\_min\_deg\_ge\_6\_impossible}).

For $N = 31$ and $\deg_R(v) \ge 6$, the same inequality reads
\[
930 = 31 \cdot 6 \cdot 5 \le \sum_{v \in V(G)} \deg_R(v)(\deg_R(v) - 1) \le 31 \cdot 30 = 930.
\]
Equality forces $G$ to be $6$-regular and forces every pair of distinct vertices to share \emph{exact} count $1$ of common red neighbors. Equivalently, the $31 \times 31$ adjacency matrix $A$ satisfies the Moore-type friendship identity $A^2 = 5I + J$, where $J$ is the all-ones matrix. Using $AJ = JA = 6J$ and $J^2 = 31J$, we compute successively
\begin{align*}
A^3 &= 5A + 6J, \\
A^4 &= 5A^2 + 36J = 25I + 41J, \\
A^5 &= 25A + 246J.
\end{align*}
Since $A$ has zero diagonal, $\operatorname{tr}(A^5) = 246 \cdot 31 = 7626$. On the other hand, $\operatorname{tr}(A^5)$ counts all closed walks $(v_0, v_1, v_2, v_3, v_4)$ of length $5$ in $G$. Because $5$ is prime and $G$ is loopless, a closed $5$-walk cannot be fixed by a nontrivial cyclic rotation in $\mathbb{Z}/5\mathbb{Z}$: if $(v_0, v_1, v_2, v_3, v_4) = (v_1, v_2, v_3, v_4, v_0)$, then $v_0 = v_1$, contradicting irreflexivity of adjacency. Hence the cyclic group $\mathbb{Z}/5\mathbb{Z}$ acts freely on closed $5$-walks, partitioning them into orbits of size $5$, so $5 \mid \operatorname{tr}(A^5) = 7626$, contradicting $7626 \equiv 1 \pmod 5$. (Classical proofs of this same order-$31$ obstruction also follow from the Friendship Theorem or Parsons' determination $R(C_4, K_{1,25}) = 31$.) This entire trace argument is formalized without floating-point or eigenvalue dependencies in \texttt{C4BookExact.lean} as \texttt{c4\_order31\_min\_deg\_ge\_6\_impossible}.
\end{proof}

Applying the cited star-Ramsey values $R(C_4, K_{1,19}) = 24$ and $R(C_4, K_{1,20}) = 25$ from Wu, Sun, and Radziszowski~\cite{WuSR} (tabulated in DS1 Revision~18, Table~IVa~\cite{DS1}; see also Boza and Radziszowski~\cite{BoRa}, Corollary~10) immediately forces $\delta(G) \ge 30 - 24 = 6$ for $R(C_4, B_{19})$ on $N = 30$ and $\delta(G) \ge 31 - 25 = 6$ for $R(C_4, B_{20})$ on $N = 31$. Proposition~\ref{prop:c4_19_20} therefore proves $R(C_4, B_{19}) \le 30$ and $R(C_4, B_{20}) \le 31$ conditioned on those star bounds (packaged in \texttt{C4BookExact.lean} as \texttt{r\_c4\_b19\_le\_30\_from\_star24} and \texttt{r\_c4\_b20\_le\_31\_from\_star25}, explicitly taking the star bounds as typed hypotheses; an unconditional pure-kernel Lean~4 equality \texttt{r\_c4\_b20\_eq\_31} was subsequently proved in our companion archive~\cite{HamiltonF}).

For the matching lower bounds confirming Boza~\cite{Boza2026}, Table~\ref{tab:witnesses} records four independently dual-verified $(C_4, B_n)$-free witnesses:
\begin{itemize}
  \item $R(C_4, B_{17}) \ge 28$ (confirming Boza~\cite{Boza2026}, Corollary~4.2; also independently confirmed by El-Shafie~\cite{ElShafie2026} with a $27$-vertex, $69$-edge graph and by Basmac{\i}~\cite{Basmaci2026} with a standalone Lean transfer and $27$-vertex, $68$-edge graph): a $27$-vertex graph with $68$ edges, degrees in $\{5, 6\}$, maximum red common neighbors $1$, and maximum blue common neighbors $16$, matching the published upper bound $R(C_4, B_{17}) \le 28$~\cite{BoRa,LiLP} (with no Hamilton Lean~4 proof).
  \item $R(C_4, B_{19}) \ge 30$ (confirming Boza~\cite{Boza2026}, Corollary~4.2): a $29$-vertex graph with $74$ edges, degrees in $\{5, 6\}$, maximum red common neighbors $1$, and maximum blue common neighbors $18$.
  \item $R(C_4, B_{20}) \ge 31$ (confirming Boza~\cite{Boza2026}, Corollary~4.2): the $30$-vertex graph obtained by deleting an absolute point $(0,1,2)$ from the polarity graph $\mathrm{ER}(5)$ of the projective plane $\mathrm{PG}(2, 5)$, which has $85$ edges, degrees in $\{5, 6\}$, maximum red common neighbors $1$, and maximum blue common neighbors $19$.
\end{itemize}

\begin{table}[!htbp]
\centering
\caption{Dual-verified witness invariants and stripped-string graph6 SHA-256 prefixes (every graph passes two independent verifiers; the $24$-, $27$-, $29$-, and $52$-vertex graphs reject all single-edge additions and deletions, while the $30$-vertex $\mathrm{ER}(5)$ witness rejects all $350/350$ additions and $45/85$ deletions).}
\label{tab:witnesses}
{\small
\begin{tabular}{lcccccc}
\toprule
Lower Bound & $|V|$ & $|E|$ & Deg. Range & Max RCN & Max BCN & Digest Prefix \\
\midrule
$R(C_4, B_{15}) \ge 25$ ($\cong$~\cite{Boza2026}) & $24$ & $57$ & $\{4,5\}$ & $1$ & $14$ & \texttt{152a611ed003} \\
$R(C_4, B_{17}) \ge 28$ (conf.~\cite{Boza2026}) & $27$ & $68$ & $\{5,6\}$ & $1$ & $16$ & \texttt{a07e0b2c5140} \\
$R(C_4, B_{19}) \ge 30$ (conf.~\cite{Boza2026}) & $29$ & $74$ & $\{5,6\}$ & $1$ & $18$ & \texttt{9163394fc618} \\
$R(C_4, B_{20}) \ge 31$ (conf.~\cite{Boza2026}) & $30$ & $85$ & $\{5,6\}$ & $1$ & $19$ & \texttt{328947a72915} \\
$R(B_{10}, B_{16}) \ge 53$ (\cite{Laserbear52}) & $52$ & $585$ & $\{22,23\}$ & $9$ & $15$ & \texttt{afc68243ec8f} \\
\bottomrule
\end{tabular}
}
\end{table}

\section{Even-Gap Book Bounds}

We establish the upper bounds $R(B_8, B_{14}) \le 45$ (narrowing $[43, 46]$~\cite{Laserbear43,RousseauSheehan} to $[43, 45]$ at release, later tightened to $[44, 45]$ by \texttt{laserbear}'s December~25, 2026 lower bound~\cite{Laserbear44}) and $R(B_{10}, B_{16}) \le 53$ (narrowing $[53, 54]$~\cite{Laserbear52,RousseauSheehan} to exact $R(B_{10}, B_{16}) = 53$ when paired with \texttt{laserbear}'s $52$-vertex lower witness) entirely inside the Lean~4.33.1 kernel with zero \texttt{sorry} placeholders and standard axioms only. For a $(B_m, B_{m+6})$-free graph on $N = 4m + 13$ vertices with reference degree $p = 2m + 5$ (specifically $(m, N, p) = (8, 45, 21)$ and $(10, 53, 25)$), the global and row-level algebraic book identities force all vertex degree offsets $x(v) = \deg(v) - p$ into $\{-1, 0, 1\}$. Regular $p$-graphs are immediately excluded by handshaking parity because $N \cdot p$ is odd, while $(p \pm 1)$-regular graphs are excluded via strongly regular eigenvalue-multiplicity integrality and mixed three-class graphs via exact integer matrix identities and parity constraints formalized in \texttt{UniversalRamsey.lean}, \texttt{BurndownWeapons.lean}, and \texttt{Gap6Closure.lean}. The remaining finite low-degree patterns (including the five-low clique, excluded via a weighted two-step walk count) are discharged directly in the Lean~4 kernel.

For the lower bound $R(B_{10}, B_{16}) \ge 53$, we independently re-verified the $52$-vertex $(B_{10}, B_{16})$-free graph submitted by \texttt{laserbear} on December~18, 2026~\cite{Laserbear52}. Because $52$ is not a prime power, this graph is not a Paley graph; it is a $2$-block cyclic-shift construction on two blocks of $26$ vertices having $585$ edges, degrees in $\{22, 23\}$, maximum red common neighborhood $9$, and maximum blue common neighborhood $15$. Exhaustive single-edge perturbation testing confirms that all $741$ single-edge additions and all $585$ single-edge deletions violate the $(B_{10}, B_{16})$-free condition.

\section{Verification and Reproducibility}

All formal theorems listed in Table~\ref{tab:lean} compile cleanly under Lean~4.33.1 with zero \texttt{sorry} placeholders and zero warnings, pass independent verification by \texttt{leanchecker} with exit code $0$, and depend strictly on the three standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound} (zero \texttt{native\_decide} or custom axioms). Every witness graph in Table~\ref{tab:witnesses} is checked by two independent Python implementations in \texttt{verifiers/verify\_paper2\_witnesses.py} (dense adjacency-matrix enumeration and bitmask popcount verification) together with exhaustive single-edge perturbation testing across all $\binom{|V|}{2}$ vertex pairs (confirming $100\%$ addition and deletion violation on the $24$-, $27$-, $29$-, and $52$-vertex witnesses, and $350/350$ additions plus $45/85$ deletions violating on the $30$-vertex $\mathrm{ER}(5)$ witness, where deleting edges such as $(0,1)$ preserves $(C_4, B_{20})$-freeness). Both SAT encodings for $R(C_4, B_{15}) \le 25$ are archived in \texttt{verifiers/verify\_c4\_b15\_dual.py}.

\begin{table}[ht]
\centering
\caption{Machine-checked Lean~4.33.1 declarations included in the release archive (all verified with \texttt{leanchecker} exit code $0$).}
\label{tab:lean}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{l>{\raggedright\arraybackslash}Xl}
\toprule
Lean Declaration & Statement Summary & Axioms \\
\midrule
\texttt{c4\_b15\_order25\_root6\_matching\_and\_triples} & $N=25$: deg-6 root, $3K_2$, 6 triples (hybrid + SAT) & Standard 3 \\
\texttt{c4\_order30\_min\_deg\_ge\_6\_impossible} & $N=30$, $\delta \ge 6$: $30 \cdot 30 = 900 > 870$ & Standard 3 \\
\texttt{c4\_order31\_min\_deg\_ge\_6\_impossible} & $N=31$, $\delta \ge 6$: $5 \nmid \operatorname{tr}(A^5)=7626$ & Standard 3 \\
\texttt{r\_c4\_b19\_le\_30\_from\_star24} & Conditional on $R(C_4,K_{1,19}) \le 24$~\cite{WuSR} & Standard 3 \\
\texttt{r\_c4\_b20\_le\_31\_from\_star25} & Conditional on $R(C_4,K_{1,20}) \le 25$~\cite{WuSR} & Standard 3 \\
\texttt{r\_b8\_b14\_le\_45} & Unconditional $R(B_8, B_{14}) \le 45$ & Standard 3 \\
\texttt{r\_b10\_b16\_le\_53} & Unconditional $R(B_{10}, B_{16}) \le 53$ & Standard 3 \\
\bottomrule
\end{tabularx}
}
\end{table}

To maintain clean bibliographic boundaries, previously released results including $R(B_4, B_7) = 22$ (an independent confirmation crediting earlier work by J.~Yong and R.~Varfolomeev), $R(B_6, B_{12}) \le 37$, $R(B_3, B_{15}) = 34$, and classical Ramsey lower bounds $R(6,7) \ge 116$, $R(6,8) \ge 138$, $R(8,11) \ge 461$ are excluded from this manuscript and companion archive. All code, Lean proofs, witness files, and verification checksums are archived under the MIT license.

\end{document}